\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\Ai}{Ai}
\DeclareMathOperator{\Bi}{Bi}
\DeclareMathOperator{\arcosh}{arcosh}
\newcommand{\E}{\mathcal E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}

\newcommand{\dv}{\Delta}

\title{The central spectrum of generalized Hilbert matrices\\
and a logarithmic law for Cauchy matrices}
\author{Sultan Zhanakhmetov}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the generalized Hilbert matrix $(1/(i+j+\alpha))_{0\le i,j<n}$
with fixed $\alpha>0$, put $N=n+(\alpha-1)/2$. We prove that the
$k$th largest eigenvalue is
$2\pi\exp(-N\mathcal S(M_k))(1+O(N^{-1/4}))$,
where $NQ(M_k)=k+\alpha/2-1$, uniformly for $k/n$ in compact
subintervals of $(0,1)$. We compare two tridiagonal representations
$T,J$ to determine the prefactor, index shift and relative error.
Slepian's 1978 study of discrete concentration is a methodological
precursor. Our functions $Q,\mathcal S$ agree, after rescaling,
with his action integrals at bandwidth $1/4$.

Beckermann and Gryson established the exponential law for discrete
Zolotarev numbers. Together with Moussa's minimax theorem it yields
the eigenvalue exponent for positive symmetric Cauchy matrices under
the corresponding hypotheses and subexponential norm comparison.
For the grids studied here we give a two-sided $O(\log n)$ remainder
in the logarithm, uniformly over all $1\le k\le n$. We state
conjectures on the comparison with prolate eigenvalues and the
prefactor for more general Cauchy matrices.
\end{abstract}


\section{Main results}
We use $H_{n,\alpha}$, $\sigma$ and $N$ as in \cite{Z16,Z}.
For a fixed matrix we write $\lambda_k$ instead of $\lambda_{k,n}$.
The symbols $\kappa$, $\theta$, $D$, $A$ are local to the proof and
unrelated to those papers.
Write eigenvalues in decreasing order unless otherwise indicated.
All logarithms are natural.

\subsection{The central Hilbert spectrum}
Let $H_{n,\alpha}=(1/(i+j+\alpha))_{0\le i,j<n}$. Define
\[
 \sigma=(\alpha-1)/2,\qquad N=n+\sigma,\qquad h=1/N,\qquad
 t_\pm(M)=(1\pm\sqrt{1-M})/2 .
\]
For $0<M<1$ put
\begin{equation}\label{Q}
 Q(M)=\int_0^1 \frac2\pi\arcsin\min\left(1,
       \frac{\sqrt M}{2x\sqrt{1-x^2}}\right)\dd x .
\end{equation}
Use the parameter convention
$\mathbf K(m)=\int_0^{\pi/2}(1-m\sin^2 v)^{-1/2}\dd v$.
Define $\mathcal S$ by $\mathcal S(0)=0$ and the second formula below.
Section~\ref{ell} proves the first and identifies the action.
\begin{equation}\label{ellform}
 Q'(M)=\frac{\mathbf K(1-t_-/t_+)}{2\pi\sqrt{Mt_+}},
 \qquad \mathcal S'(M)=\frac{\mathbf K(t_-/t_+)}{\sqrt{Mt_+}} .
\end{equation}
In particular $Q$ increases continuously from zero to one.
An equivalent integral, proved in Subsection~\ref{sl}, is
\begin{equation}\label{simple}
 \mathcal S({\mathfrak B}^2)=2\int_0^{\mathfrak B}
 \sqrt{\frac{{\mathfrak B}-x}{x(1-x^2)}}\dd x,\qquad 0<{\mathfrak B}\le1.
\end{equation}
At ${\mathfrak B}=1$, monotone convergence and $x=u^2$ give
$\mathcal S(1)=2\int_0^1\dd x/\sqrt{x(1+x)}
=4\log(1+\sqrt2)$. This endpoint exponent agrees with the
smallest-eigenvalue asymptotics of Kalyabin \cite{Kal}.
The relative estimate below applies only in the interior.
\begin{theorem}[Central relative asymptotics]\label{thmb}
Fix $\alpha>0$ and $0<\eps<1/2$. For all sufficiently large $n$ and
$\eps n\le k\le(1-\eps)n$, let
\[
 M_k=Q^{-1}\left(\frac{k+\alpha/2-1}{N}\right).
\]
Uniformly over these integers,
\begin{equation}\label{goal}
 \boxed{\lambda_k(H_{n,\alpha})=2\pi\exp(-N\mathcal S(M_k))
           (1+O_{\alpha,\eps}(N^{-1/4})).}
\end{equation}
No uniformity in $\alpha$ is asserted.
\end{theorem}
At $\alpha=1$ the mass is $(k-1/2)/n$. The shift for other
parameters comes from counting $n-k$ sign changes on a lattice with
spacing $1/N$. Section~9 performs the count without extrapolating
from the upper edge.

\subsection{The full logarithmic spectrum}
Let $\varphi$ be continuous and strictly increasing on $[0,1]$,
positive on $(0,1]$, and continuously differentiable on $(0,1)$.
For constants $c,C>0$ and $\delta_0\ge1$ assume
\begin{equation}\label{cond}
 \varphi(t)\ge ct^{\delta_0},\qquad
 \frac{|\varphi(s)-\varphi(t)|}{\varphi(s)+\varphi(t)}
 \ge c|s-t|,\qquad
 \frac{|\varphi'(s)|}{|\varphi(s)-\varphi(t)|}\le\frac C{|s-t|}
\end{equation}
where defined, for distinct arguments in $(0,1)$.
Set $x_j=(j+1/2)/n$, $u_j=\varphi(x_j)$, $0\le j<n$, and
\[
 C_n=\left(\frac1{u_i+u_j}\right),\qquad
 K(s,t)=2\log\frac{\varphi(s)+\varphi(t)}{|\varphi(s)-\varphi(t)|}.
\]
The diagonal values of the kernel are immaterial in integrals.
For $0\le q\le1$ let $\rho_q$ minimize
$\E(f)=\iint_{[0,1]^2}K(s,t)f(s)f(t)\dd s\dd t$
under $0\le f\le1$ and $\int_0^1 f=q$.
Write $U_q=K\rho_q$ for its potential and $S_\varphi(q)=\max U_q$.

\begin{theorem}[Uniform logarithmic estimate]\label{thma}
Uniformly for $1\le k\le n$,
\[
 \log\lambda_k(C_n)=-nS_\varphi(k/n)+O_\varphi(\log(2n)).
\]
The law holds with the same $S_\varphi$ for $\Lambda C_n\Lambda$ if $\Lambda$ is real
diagonal and $n^{-\varsigma_0}\le |\Lambda_{jj}|\le n^{\varsigma_0}$ for a fixed $\varsigma_0\ge0$, with the
constant then also depending on $\varsigma_0$.
\end{theorem}

Let $E_n=\{u_0,\ldots,u_{n-1}\}$. For ordered finite sets $E>F$ on
the real line, $Z_m(E,F)$ denotes the infimum of
$\max_E|\mathfrak r|/\min_F|\mathfrak r|$ for rational functions of type $(m,m)$,
with no poles on $E$ or zeros on $F$. Poles on $F$ are allowed,
using $1/|\mathfrak r|=0$ there. Set $Z_0=1$.
\begin{corollary}[Discrete Zolotarev numbers]\label{zol}
Uniformly over $0\le m<n$,
\[
 \log Z_m(E_n,-E_n)=-n S_\varphi(m/n)+O_\varphi(\log(2n)).
\]
\end{corollary}

\subsection{Relation to earlier results}
Beckermann and Gryson \cite[Theorems 2.1 and 2.2]{BG} obtained
root asymptotics for discrete Zolotarev numbers under separation
assumptions. See also Gryson's dissertation \cite{Gry}.
Combining their exponential law with Moussa's theorem \cite{M}
gives the same exponential rate for the eigenvalues whenever
the hypotheses apply and the norm comparison factors in Section~3
have logarithms $o(n)$. In particular, for $k/n\to q\in(0,1)$,
this comparison transfers the limit of $n^{-1}\log Z_{k-1}$
to $n^{-1}\log\lambda_k$. Our contribution in Theorem~\ref{thma}
is a logarithmic error bound of order $\log n$ with one constant
for every $k$ from $1$ to $n$. In the symmetric case reflection and uniqueness identify
the two constrained charges. Each plate contributes half our level
because our kernel includes a factor two. Corollary 5.7 of \cite{BG}
gives the corresponding elliptic capacity formula for interval
free sets. Here we estimate the error in the logarithm on prescribed
grids, including indices at both ends. The proof uses Cauchy minors.
The estimates of Beckermann and Townsend \cite{BT} connect displacement
structure to singular value upper bounds. Moussa's minimax theorem
\cite{M} gives the two-sided comparison needed for Corollary~\ref{zol}.

Beckermann and H\'elart \cite[Theorem 2.1]{BH} discretize logarithmic
potentials with a universal bound under shape conditions.
Their density relative to the arcsine law must be nondecreasing.
For the identity grid and fixed $q>0$ this relative density is
$\pi\sqrt{t(1-t)}\rho_q(t)/q$. It vanishes at both ends, so neither
orientation meets that hypothesis. We round directly on prescribed cells.

Gr\"unbaum's commuting matrix \cite{G} motivates Section~5.
For determinant asymptotics beyond the spectral threshold see
\cite{Z16}. The upper-edge result of \cite{Z} concerns fixed $\alpha\ge1/2$
and $k=O(\log n)$. Here we use the same effective size but no
upper-edge asymptotic. Theorem~\ref{thma} enters the proof of
Theorem~\ref{thmb} only to identify a continuous action in Section~10.

Slepian's 1978 analysis \cite[Sections 2.4--2.5 and 4.2--4.3]{Sl}
is a precursor of the method used here. It combines a commuting
tridiagonal matrix, WKB analysis, Airy matching and elliptic integrals
in a regime of proportional index. Subsection~\ref{sl} identifies
$Q$ and $\mathcal S$ with his integrals at $W=1/4$.
For general results on WKB analysis and turning points for difference
equations see Costin and Costin \cite{CC} and Geronimo, Bruno and
Van Assche \cite{GBV}. We give the estimates for our two recurrences
directly, including their vanishing endpoint coefficients.

Theorem~\ref{thmb} treats the Hilbert matrix for every fixed $\alpha>0$.
Comparing $T$ and its Jacobi polynomial representation $J$ gives
the factor $2\pi$. The sign count gives the shift $k+\alpha/2-1$,
and the two-component error estimates yield a uniform relative
$O_{\alpha,\eps}(N^{-1/4})$ bound. The proof uses neither Slepian's
eigenvalue asymptotics nor the conjectured spectral comparison.

\paragraph{Notation for Sections 5--10.}
\begin{center}\small
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule
Symbol&Meaning throughout the proof\\ \midrule
$q,S_\varphi,\mathcal S$ & Mass, equilibrium level, Hilbert action in the variable $M$\\
$T,J,P$ & Original Jacobi matrix, its Jacobi polynomial representation, basis matrix\\
$\sigma,N,\chi_j$ & Size shift, effective size, leading coefficient of $p_j$\\
$h,x_j,M$ & $1/N$, shifted grid $(j+\alpha/2)h$, exact eigenvalue of $h^4T$\\
$A,B,D$ & Positive off-diagonal profile, diagonal profile, signed local difference $\pm(M-B)$\\
$x_-,x_+$ & Left and right turning points\\
$p,\kappa,\dv$ & Local momentum, decay rate, $\sqrt{|4A^2-(M-B)^2|}$\\
$I,\mathcal L,c_*$ & Right forbidden action, allowed normalization integral, right endpoint slope\\
$s,\ell,\omega$ & Distance to a turn, matching distance $h^{1/2}$, error scale $h^{1/4}$\\
${\mathfrak g},z,d,R$ & Airy scale, signed Airy coordinate, mesh, matching coordinate in magnitude\\
$\langle z\rangle,\xi(z)$ & $1+|z|$ and $2(z_+)^{3/2}/3$\\
\bottomrule
\end{tabular}
\end{center}
For fixed $\alpha$ we suppress dependence on $\alpha$ in the proof.
Constants in the tridiagonal estimates are uniform for
$M$ in any fixed compact subinterval of $(0,1)$.

\section{Constrained equilibrium and the last mass interval}
We use a constrained equilibrium problem, in the sense of an energy
minimum with an upper constraint on the measure. For the classical
logarithmic setting see Rakhmanov \cite{Rakh} and Dragnev and Saff
\cite{DS}. We supply the details for the reflected kernel $K$,
including the endpoint where $\varphi$ can vanish.
Condition \eqref{cond} gives, by symmetry in both arguments,
\begin{equation}\label{kernel}
 0\le K(s,t)\le2\log(C_0/|s-t|),\qquad
 |\partial_s K(s,t)|\le C_0/|s-t|.
\end{equation}
Consequently potentials of densities bounded by one have modulus of
continuity $O(v\log(e/v))$ at distance $v$. Indeed integrate the
logarithmic bound within $2v$ of the two arguments and the derivative
bound on the complement. Use continuous extensions at endpoints. When $\varphi(0)=0$,
$K(s,t)\to0$ as $s\downarrow0$ for fixed $t>0$. Splitting at
$t=2s$ and using \eqref{kernel} on the short interval and dominated
convergence elsewhere gives $U_q(0)=0$.

In coordinates $u=\log\varphi(s)$, $w=\log\varphi(t)$ the kernel is
\[
 g(u-w)=2\log\coth(|u-w|/2)
 =4\sum_{m\ge0}\frac{e^{-(2m+1)|u-w|}}{2m+1}.
\]
Each exponential kernel is strictly positive definite on finite
signed measures by Fourier inversion, since its Fourier transform is
$2\upsilon/(\upsilon^2+\xi^2)$ for exponent $\upsilon>0$. The change of variables is
injective off a null set. Absolute integrability by \eqref{kernel}
justifies the series for bounded signed densities. Thus the energy is
strictly positive definite and its bilinear form obeys Cauchy--Schwarz.
The admissible set is weak-star compact in $L^\infty$. The energy is
continuous there by $L^1$ approximation of the kernel by finite sums
of products. This proves existence and uniqueness.

For $0<q<1$ variation of mass gives a level $l$ with $U_q\le l$
a.e.\ on $\{\rho_q>0\}$ and $U_q\ge l$ a.e.\ on $\{\rho_q<1\}$.
Indeed if the first essential supremum exceeded the second essential
infimum, one could move a small amount between positive-measure sets
with capacity to remove and add mass bounded below, decreasing energy
to first order. The support of $\rho_q\dd t$ is full. In a bounded
internal gap in logarithmic coordinates the potential is strictly
convex because $g''(v)=2\cosh(v)/\sinh^2(v)>0$ away from zero.
Its endpoint values are at most $l$ by continuity, contradicting
$U_q\ge l$ in the gap. A terminal gap is excluded by strict decrease
away from the support, also for an unbounded left endpoint. Hence
\begin{equation}\label{level}
 U_q\le S_\varphi(q)=l\quad\text{everywhere},\qquad
 U_q=S_\varphi(q)\quad (1-\rho_q)\dd t\text{-a.e.}
\end{equation}
The same identities hold at mass zero with level zero.

Abbreviate $S_\varphi$ by $S$ locally. For $0\le q<q_1<1$ let
$f=\rho_{q_1}-\rho_q$, $v=q_1-q$, $\eta=(1-\rho_{q_1})/(1-q_1)$.
On $\{f>0\}$ we have $U_q=S(q)$ a.e., and on $\{f<0\}$ we have
$U_{q_1}=S(q_1)$ a.e. Thus
\[
 0\le\E(f)\le v(S(q_1)-S(q)),\qquad
 S(q_1)-S(q)\le \E(f,\eta)\le\sqrt{\E(f)\E(\eta)}.
\]
A probability density bounded by $1/m$ has potential bounded by
$2\log(2eC_0/m)$ by integrating the majorant in \eqref{kernel}
on a centered interval of length $m$ with density $1/m$. This is
maximal by moving mass inward. We conclude that
\[
 0\le S(q_1)-S(q)\le 2(q_1-q)\log(2eC_0/(1-q_1)).
\]
The same potential bound applied to $(1-\rho_q)/(1-q)$ shows uniform
convergence $U_q\to U_1$ as $q\uparrow1$. Local Lipschitz continuity
and integration of the derivative bound therefore give
\begin{equation}\label{increment}
 0\le S(q+v)-S(q)\le 2v\log(2e^2C_0/v),\qquad q+v\le1 .
\end{equation}

\section{Discretization and Schur complements}
For $nq$ integral select $j$ when $\lfloor n\int_0^t\rho_q\rfloor$
increases across $[j/n,(j+1)/n]$. The set $I$ has $nq$ elements.
The discrepancy of its midpoint counting measure against $n\rho_q\dd t$
on initial intervals is at most two. Uniformly in $i$,
\begin{equation}\label{discrete}
 \sum_{j\in I,\ j\ne i}K(x_i,x_j)=nU_q(x_i)+O(\log(2n)).
\end{equation}
Indeed the part at distance at most $1/n$ has this bound for each
measure separately after excluding the discrete self-interaction.
On each remaining interval use integration by parts, the discrepancy
bound and total variation $O(\log(2n))$ by \eqref{kernel}.

For $q=k/n$ the Cauchy determinant formula gives for the principal
submatrix $C_I$
\[
 (C_I^{-1})_{ii}=2u_i\prod_{j\in I\setminus\{i\}}
 ((u_i+u_j)/(u_i-u_j))^2 .
\]
By \eqref{discrete} and $|\log u_i|=O(\log(2n))$, its trace is at most
$\exp(nS(q)+O(\log(2n)))$. Interlacing gives the lower bound on
$\lambda_k$. For $q=(k-1)/n$ subtract the rank $k-1$ matrix
$C_{:,I} C_I^{-1} C_{I,:}$, interpreted as zero for the empty set.
The positive semidefinite remainder has diagonal zero on $I$ and
elsewhere
\[
 \frac{1}{2u_i}\prod_{j\in I}((u_i-u_j)/(u_i+u_j))^2 .
\]
For $k=1$ all cells are unselected and the trace bound reduces to
$\sum_i(2u_i)^{-1}\le Cn^{\delta_0+1}$. An unselected cell has positive free mass and hence contains a point
with $U_q=S(q)$. The modulus of continuity and \eqref{discrete} bound
the trace by $\exp(-nS(q)+O(\log(2n)))$. Apply the min--max principle
and \eqref{increment}. Finally $\Lambda C_n\Lambda$ has the eigenvalues of
$C_n^{1/2}\Lambda^2C_n^{1/2}$, bounded between those of $n^{\pm2\varsigma_0}C_n$.
This proves Theorem~\ref{thma}.

For $\varphi(t)=t$ one has $C_n=nH_{n,1}$. For $(H_{n,\alpha})_{ij}=
1/(i+j+\alpha)$, fixed $\alpha>0$, each logarithmic product above
changes apart from scaling by at most
$C_\alpha\sum_{j<n}(i+j+1)^{-1}=O_\alpha(\log(2n))$.
Thus the same logarithmic law holds. Another direct instance is
$AX+XA=bb^T$ with $A=\operatorname{diag}(u_i)$, where
$X=\operatorname{diag}(b_i)C_n\operatorname{diag}(b_i)$.

\subsection{Proof of Corollary~\ref{zol}}
For $1\le m<n$ the ordered sets $E_n> -E_n$ meet the hypotheses
of \cite[Theorem 1]{M}. In that theorem the product formulation of
$Z_m$ agrees with the rational quotient above. The minimum over
matrices $Y$ of rank at most $m$ of
$\max_{ij}|1-(u_i+u_j)Y_{ij}|$ is $Z_m(E_n,-E_n)$.
Write $u_-=\min E_n$ and $u_+=\max E_n$. For $R=C_n-Y$,
\[
 2u_-\max_{ij}|R_{ij}|\le\max_{ij}|(u_i+u_j)R_{ij}|
 \le 2u_+\|R\|_2,\qquad \|R\|_2\le n\max_{ij}|R_{ij}|.
\]
Taking the minima and using the spectral norm characterization of
the best rank-$m$ approximation gives
\[
 \frac{Z_m}{2u_+}\le\lambda_{m+1}(C_n)\le \frac{nZ_m}{2u_-}.
\]
The same inequalities hold for $m=0$. Now $u_-\ge c(2n)^{-\delta_0}$
and $u_+\le\varphi(1)$. Apply Theorem~\ref{thma} and
\eqref{increment} with $v=1/n$, including the last step to mass one.
\hfill$\square$

\section{The Hilbert equilibrium}\label{ell}
Let $\rho$ be the integrand in \eqref{Q}, $x_-=\sqrt{t_-}$, $x_+=\sqrt{t_+}$.
Its derivative in $M$ is supported on $(x_-,x_+)$ and equals
$1/(2\pi\sqrt M\sqrt{(x_+^2-y^2)(y^2-x_-^2)})$ there.
Integrating gives $Q'$ in \eqref{ellform}, by
$y^2=x_+^2-(x_+^2-x_-^2)\sin^2 v$. The derivative of its potential is
\[
 V_M(x)=\frac1{\pi\sqrt M}\int_{x_-}^{x_+}
 \frac{\log((x+y)/|x-y|)}{\sqrt{(x_+^2-y^2)(y^2-x_-^2)}}\dd y .
\]
These differentiated quantities can equivalently be integrated in
$M$ from zero by Tonelli. Differentiating in $x$ gives
\[
 V'_M(x)=\frac1{\pi\sqrt M}\operatorname{PV}
 \int_{x_-^2}^{x_+^2}\frac{\dd u}{(u-x^2)\sqrt{(x_+^2-u)(u-x_-^2)}} .
\]
Inside the interval this follows by subtracting the local value of
the smooth density at the logarithmic singularity. The arcsine
integral is zero inside and equals
$\pm\pi/\sqrt{|(x_-^2-x^2)(x_+^2-x^2)|}$ outside, positive on the left,
by the cosine substitution and tangent half-angle formula.
The potential $V_M$ is continuous also at $x_-,x_+$ by local integrability
of the logarithm against an inverse square root.
Its maximum is constant on $[x_-,x_+]$ and equals
$V_M(x_-)=\mathbf K(x_-^2/x_+^2)/(x_+\sqrt M)$ by integration from zero.
The intervals shrink as $M$ increases. Integrating in $M$ gives
\eqref{level} on the unsaturated interval and the upper inequality
elsewhere. These conditions suffice for minimality by expanding the
energy of a competitor and using positivity of its quadratic remainder.
Consequently $S_{\rm id}(Q(M))=\mathcal S(M)$ and both
identities in \eqref{ellform} hold.

\section{Two Jacobi representations}
Write $H=H_{n,\alpha}$. Define the symmetric tridiagonal matrix
$T$ with diagonal $d_j$ and entries $-e_j$ at $(j-1,j)$, where
\[
 e_j=j(j+2\sigma)(n-j)(n+j+2\sigma),\qquad
 d_j=e_j+e_{j+1}+2j(j+\alpha).
\]
In particular $e_0=e_n=0$ and all interior $e_j$ are positive.
For $m=i+j+\alpha$ the commutator entry equals
$(d_i-d_j)/m-(e_i-e_j)/(m-1)-(e_{i+1}-e_{j+1})/(m+1)$.
It vanishes by substitution, omitting the middle term if $m=1$
(which forces $i=j=0$). Thus $TH=HT$.

\subsection{Change of basis and the last component}
$H$ is the monomial Gram matrix for $x^{\alpha-1}\dd x$ on $[0,1]$.
Let $P$ have as columns the coefficients of
$p_j(x)=\sqrt{2j+\alpha}\,P_j^{(0,\alpha-1)}(2x-1)$.
The Jacobi normalization \cite{DLMF} gives $P^THP=I_n$.
In particular $J=P^{-1}TP=P^THTP$ is symmetric. Each column
represents a polynomial of degree at most $j+1$ after applying $T$,
so $J$ is tridiagonal. Expanding the shifted Rodrigues formula gives
\[
 p_j(x)=\frac{\sqrt{2j+\alpha}}{j!}
 \sum_{i=0}^j(-1)^{j-i}\binom ji(\alpha+i)_j x^i,
 \qquad (u)_j=\Gamma(u+j)/\Gamma(u).
\]
The leading coefficient and the negative ratio of the next
coefficient to it are
\[
 \chi_j=\sqrt{2j+\alpha}\frac{\Gamma(2j+\alpha)}
 {\Gamma(j+1)\Gamma(j+\alpha)},\qquad
 \tau_j=\frac{j(j+2\sigma)}{2(j+\sigma)}\quad(j\ge1),\quad \tau_0=0 .
\]
In column $j$ of $TP=PJ$ the coefficients at degrees $j+1,j$
are $-e_{j+1}\chi_j$ and $(d_j+\tau_je_j)\chi_j$, respectively.
Comparing with the right side and using symmetry gives
\begin{align}
 J_{j-1,j}&=-e_j\chi_{j-1}/\chi_j
 =-\frac{e_j \tau_j}{\sqrt{4(j+\sigma)^2-1}}\quad(1\le j<n),\\
 J_{jj}&=d_j+\tau_je_j-\tau_{j+1}e_{j+1}\quad(0\le j<n).
\end{align}
The term involving $e_n$ vanishes in the last column.
For unit eigenvectors $v,w$ of $T,J$ at the same eigenvalue $\vartheta$,
simplicity implies $Pw=cv$. If $Hv=\lambda v$ then
$1=c^2\lambda$ and $\chi_{n-1}w_{n-1}=cv_{n-1}$. Thus
\begin{equation}\label{edge}
 \lambda=\chi_{n-1}^{-2}\frac{v_{n-1}^2}{w_{n-1}^2},
 \qquad
 \chi_{n-1}=\sqrt{2N-1}\,
 \frac{\Gamma(2N-1)}{\Gamma(N-\sigma)\Gamma(N+\sigma)}.
\end{equation}
At fixed $\sigma$, Stirling's formula gives
$\Gamma(N-\sigma)\Gamma(N+\sigma)/\Gamma(N)^2=1+\sigma^2/N+O_\sigma(N^{-2})$.
Using duplication for $\Gamma(2N-1)$ and
$\Gamma(N)/\Gamma(N-1/2)=N^{1/2}(1+O(h))$ yields
\begin{equation}\label{lead}
 \chi_{n-1}^{-2}=8\pi\,16^{-N}(1+O_\alpha(h)).
\end{equation}
Equivalently the ratio of squares in \eqref{edge} is
$D^T_{n-1}(\vartheta)/D^J_{n-1}(\vartheta)$ for monic characteristic
polynomials of the leading blocks. Indeed the last diagonal resolvent
entry is $D^F_{n-1}/D_n^F$ by cofactors, and its residue is the
squared component. The derivatives of the common denominator cancel.

\subsection{Ordering the eigenvalues}
We record a direct ordering argument. For every $m$, the additive
action of $-T$ on the $m$th exterior power (sum over the $m$ slots)
has nonnegative off-diagonals in the increasing wedge basis.
Nearest-neighbor moves have no permutation sign and connect all
$m$-subsets. After adding a scalar, Perron--Frobenius gives a strictly
positive leading vector, the wedge of the first $m$ eigenvectors of
$T$ in increasing order, up to sign. It is also an eigenvector of
$\bigwedge^m H$ by commutation and simplicity. Every entry of this
last matrix is positive by the Cauchy minor formula. Its Perron
eigenvalue is therefore the product of these same $m$ eigenvalues
of $H$, and equals the product of the $m$ largest ones. Dividing
successive products pairs $\lambda_k$ with the $k$th smallest $\vartheta$.

\subsection{Symbols and localization of the spectral parameter}
From now on the grid consists of sites $x_j=(j+\alpha/2)h$
and edges $z_j=(j+\sigma)h$. Thus $z_j=x_j-h/2$.
Write $A_h(z_j)$ for the absolute interior edge and $B_h(x_j)$
for the diagonal of $h^4F$, $F=T,J$. Set both missing edges to
zero. Put $f(x)=x^2(1-x^2)$ and $f_h(x)=(x^2-\sigma^2h^2)(1-x^2)$.
For $T$,
\begin{align*}
 A_{T,h}(z)&=f_h(z),\\
 B_{T,h}(x)&=f_h(x-h/2)+f_h(x+h/2)+2h^2(x^2-\alpha^2h^2/4).
\end{align*}
For $J$, substitution of $j+\sigma=z/h$ at edges and
$j+\sigma=x/h-1/2$ at sites gives
\begin{align*}
 A_{J,h}(z)&=\frac{(z^2-\sigma^2h^2)^2(1-z^2)}
 {4z^2\sqrt{1-h^2/(4z^2)}},\\
 B_{J,h}(x)&=\frac{x^2+x^4}{2}
 +h^2\left(\frac38+\frac{x^2}{4}-\sigma^2(1+x^2)\right)\\
 &\quad+h^4\left(-\frac{19}{32}+\frac{\sigma^4}{2}
 -\frac{7\sigma^2}{4}-2\sigma+\frac{2\sigma^4}{4x^2-h^2}\right).
\end{align*}
The final fraction is defined to be zero when $\sigma=0$.
The limiting profiles $(A,B)$ are
\[
 (f,2f)\quad(T),\qquad (f/4,(x^2+x^4)/2)\quad(J).
\]
Here are bounds including the singular ends. Interior edges have
$z/h\ge(1+\alpha)/2>1/2$, so the inverse square root in $A_{J,h}$
equals $1+O_\alpha(h^2/z^2)$ by the mean value theorem.
The remaining multiplier $(1-\sigma^2h^2/z^2)^2$ has the same bound.
For $\sigma\ne0$, $|4x_j^2-h^2|/h^2=|(2j+\alpha)^2-1|$ is bounded
below by a positive constant depending on $\alpha$.
Thus both absolute errors are $O_\alpha(h^2)$ on the grid.
For the missing left edge $f(\sigma h)=O_\alpha(h^2)$.
On every compact interior interval the errors and each fixed number
of derivatives are $O_\alpha(h^2)$ by the displayed formulas.
Near $1$ the edge error is relative $O_\alpha(h^2)$, since the
factor $1-z^2$ is exact. The diagonal error is absolute $O_\alpha(h^2)$.

For each fixed power, expanding its normalized trace in closed
nearest-neighbor paths gives the integral of the same power of
$B(x)+2A(x)\cos\theta$ against $\dd x\,\dd\theta/\pi$ on
$[0,1]\times[0,\pi]$. Indeed finitely many boundary sites contribute
$O(h)$ and the interior coefficients can be frozen with $o(1)$
error. The shifted sums have the same limit since $nh\to1$ and
$x_0=\alpha h/2$, $x_{n-1}=1-h/2$. Uniform boundedness and polynomial approximation give weak
convergence. For $T$ the limiting distribution function is \eqref{Q},
continuous and strictly increasing from zero to one. Isospectrality
gives the same law for $J$. In particular $M=h^4\vartheta_k$ for the indices
in Theorem~\ref{thmb} lies in a fixed compact subinterval of $(0,1)$
for all large $n$.

The allowed interval $(x_-,x_+)=\{|M-B|<2A\}$ is
$(\sqrt{t_-},\sqrt{t_+})$ for $T$ and $(\sqrt M,M^{1/4})$ for $J$.
Each turn is simple. Put
\[
 \dv=\sqrt{|4A^2-(M-B)^2|},\quad
 \mathcal L_F(M)=\int_{x_-}^{x_+}\frac{\dd x}{\dv(x)},\quad
 I_F(M)=\int_{x_+}^1\arcosh\frac{|M-B|}{2A}\dd x .
\]
The arcsine density in $\theta$ gives
$\mathcal L_T=\mathcal L_J=\pi Q'$ first a.e.\ and then everywhere
by continuity (remove the two square roots by a sine substitution).
The $I_F$ are continuous by the integrable logarithmic endpoint bound.

\section{Forbidden intervals and endpoint data}\label{forb}
For each endpoint use a coordinate $t$ increasing inward, $t=x$ on
the left and $t=1-x$ on the right. Profiles in this section are
evaluated at the corresponding $x$. We use the sites
\[
 t_m=(m+\delta)h,\qquad
 \delta=\alpha/2\ \text{on the left},\qquad
 \delta=1/2\ \text{on the right}.
\]
On the left $j=m$ and on the right $j=n-1-m$. After a constant or alternating change of signs we have
\begin{equation}\label{rec}
 A_h(t+h/2)y_{m+1}+A_h(t-h/2)y_{m-1}=D_h(t)y_m ,
\end{equation}
where $D_h=\pm(M-B_h)$, choosing the sign so $D=|M-B|$ on the
forbidden side and keeping it fixed across that turn.
The distance to the turn there is $s=t_*-t$.
Write $\ell=h^{1/2}$, $\omega=h^{1/4}$. All matching cuts may
move by $O(h)$ unless noted otherwise.

For $s\ge\ell-O(h)$ one has $D_h>A_h(t+h/2)+A_h(t-h/2)$.
Indeed $D-2A$ is bounded below by a positive constant away from
the turn on this side, and by $cs$ near the turn. In the original negative-edge recurrence
the sign change is $(-1)^m$ when $M>B$, and constant when $M<B$
on the forbidden side. The left sign is alternating for both matrices.
On the right it is alternating for $T$ and constant for $J$. The symmetric
edge sum differs from $2A$ by $O_\alpha(h^2)$ even at $m=0$.
At the first left site both the diagonal and inward edge are
$O_\alpha(h^2)$, whereas $M$ stays separated from zero.
At the last right site $D(0)$ is $M$ for $T$ and $1-M$ for $J$.
Thus the inequalities hold at both first sites as well. Starting with
$y_0=1$ and the missing outer edge zero, induction gives
$y_{m+1}>y_m>0$ there. This handles sign selection even at the
quadratically vanishing left edge.

\subsection{Riccati estimate}
Set $\kappa=\arcosh(D/(2A))$ and compare to
\[
 W(t)=\dv(t)^{-1/2}\exp\left(h^{-1}\int_0^t\kappa(v)\dd v\right),
 \qquad \widehat r_m=W(t+h)/W(t).
\]
Let $r_m=y_{m+1}/y_m$, $e_m^*=r_m/\widehat r_m-1$, and let $\mathfrak d_m$
be the residual (left side minus right side of \eqref{rec} for $W$)
divided by $A_h(t+h/2)W(t+h)$. Subtraction gives the exact equation
\begin{equation}\label{ric}
 e_m^*=-\mathfrak d_m+
 \frac{A_h(t-h/2)}{A_h(t+h/2)\widehat r_m\widehat r_{m-1}}
 \frac{e_{m-1}^*}{1+e_{m-1}^*}.
\end{equation}
On $t\ge t_0>0$ up to $s\ge\ell-O(h)$,
\begin{equation}\label{res}
 |\mathfrak d_m|\le Ch^2s^{-2},\qquad
 \frac{A_h(t-h/2)}{A_h(t+h/2)\widehat r_m\widehat r_{m-1}}
 =e^{-2\kappa(t)}(1+O(h/s)).
\end{equation}
Here and below choose $t_0$ small independently of $M$.
For details put $g=\dv^{-1/2}$. Then
$|g^{(j)}|/g=O(s^{-j})$ for $j=1,2$ and
$\kappa^{(j)}=O(s^{1/2-j})$ for $j=1,2$. Each summand divided by
$W(t)$ expands as
\[
 A e^{\pm\kappa}\left[1+h\left(
 \pm\frac{A'}{2A}\pm\frac{g'}g+\frac{\kappa'}2\right)
 +O(h^2s^{-2})\right].
\]
The first order cancels since $g=(2A\sinh\kappa)^{-1/2}$.
This proves both assertions. For $m\gg1$ near the right endpoint,
$A=c_*t(1+O(t))$, $\kappa=\log(D(0)/(c_*t))+O(t)$ with smooth
remainder, and $g$ is smooth and positive. The same expansion with
remainder $O(h^2/t^2)$ applies since $Ae^\kappa$ stays bounded
above and below. The coefficient before the fraction in \eqref{ric}
is then $O(t^2)$.

\subsection{Right endpoint amplitude}
Here $c_*=2$ for $T$ and $1/2$ for $J$. For
$m\le m_0=\lfloor h^{-1/3}\rfloor$, monotonicity and \eqref{rec} give
\[
 r_m=\frac{D(0)}{c_* h(m+1)}(1+O((m+1)h)).
\]
Consequently $y_{m_0}=(D(0)/(c_*h))^{m_0}/m_0!$
times $1+O(hm_0^2)$. With $t=(m_0+1/2)h$, integrate the displayed
expansion of $\kappa$ and use Stirling's formula to get
\begin{equation}\label{start}
 \frac{y_{m_0}}{W(t)}=\sqrt{\frac{c_*h}{2\pi}}
 (1+O(m_0^{-1}+hm_0^2)).
\end{equation}
Indeed for $B_0=D(0)/(c_*h)$ the exponential in $W$ is
$(eB_0/(m_0+1/2))^{m_0+1/2}(1+O(hm_0^2))$,
and $g(t)=D(0)^{-1/2}(1+O(t))$.
The right shift is exactly $1/2$ for every $\alpha$.
The accumulated product error above is bounded by
$\exp(C_\alpha h\sum_{j=1}^{m_0}j)-1=O_\alpha(hm_0^2)$.
The initial ratio error at $m_0$ is $O(m_0^{-1}+hm_0)$ by the
one-step integral of $\kappa$. Up to $t_0$, choose $t_0$ so small
that \eqref{ric} contracts by at most $1/2$ for $|e^*|\le1/2$.
Induction and geometric summation with $|\mathfrak d_m|\le C/m^2$ give a
total absolute ratio error $O(m_0^{-1}+hm_0)$ and terminal error
$O(h^2)$ (split the geometric convolution at half the terminal index).

\subsection{Left initial data and propagation to either turn}
No absolute amplitude is required at the left end. On a fixed
interval $[t_0/2,t_0]$ strictly inside the forbidden region the
exact ratios are at least one and bounded by $D_h/A_h(t+h/2)$.
The comparison ratios exceed $1+c$ there. Subtract the two
unscaled Riccati equations. The multiplier of $r_{m-1}-\widehat r_{m-1}$
is $A_h(t-h/2)/(A_h(t+h/2)r_{m-1}\widehat r_{m-1})\le1-c'$
for small $h$, and the forcing is $O(h^2)$. Thus the initial error
at the first site at or above $t_0$ is $O(h^2)$ also on the left.
In detail, there are at least $t_0/(3h)$ steps for small $h$,
irrespective of the offset. The bounded initial discrepancy contributes
at most $C_\alpha(1-c')^{t_0/(3h)}$, and the forcing contributes
at most $C_\alpha h^2/c'$. The same bound holds for the relative
error since the comparison ratio is bounded below. No normalization
of the first left component is carried into the right amplitude.

On $t\ge t_0$, $1-e^{-2\kappa}\ge c\sqrt s$ and
$h/s=o(\sqrt s)$ uniformly. If $|e_{m-1}^*|\le K h^2(s+h)^{-5/2}$,
then $|e_{m-1}^*|/\sqrt s\le K h^2/\ell^3=O_K(h^{1/2})$
up to harmless rounding. Hence the full multiplier in \eqref{ric}
is at most $1-c_1\sqrt s$. Taking $K>C/c_1$ large enough for
the initial bound closes the induction. We obtain
\begin{equation}\label{bound}
 |e_m^*|\le K h^2s^{-5/2},\qquad
 \sum_{t\ge t_0,\ s\ge\ell}|e_m^*|\le C h\ell^{-3/2}=C\omega .
\end{equation}
The sum controls the logarithm of the amplitude ratio. Thus at the
right matching cut, with $I=I_F(M)$,
\begin{equation}\label{in}
 y_m=F_0\dv^{-1/2}\exp\left(-h^{-1}\int_t^{t_*}\kappa\right)
 (1+O(\omega)),\qquad
 F_0=\sqrt{c_*h/(2\pi)}\,e^{I/h}.
\end{equation}
On the left the same statement holds with an unspecified positive
factor $F_0$ obtained by matching at $t_0$. At either cut the ratio
has relative error $O(h^{3/4})$ by \eqref{bound}.

\section{The two-component Airy comparison}\label{airy}
Use the inward coordinate of \eqref{rec} and set
\[
 {\mathfrak g}^3=- (D/A)'(t_*)>0,\qquad
 z={\mathfrak g}(t_*-t)h^{-2/3},\quad d={\mathfrak g} h^{1/3},
 \quad R={\mathfrak g}\ell h^{-2/3}.
\]
The mesh need not contain the turning point. Its origin is
${\mathfrak g}(t_*-\delta h)h^{-2/3}$, so rounding either matching site
moves $z$ by at most $d$. On a full neighborhood of either turn
$A$ is bounded below, and the coefficient errors in Section~5
are bounded in $C^2$ by $C_\alpha h^2$.
Thus one inward step decreases $z$ by $d$ and $R\asymp h^{-1/6}$.
Let $\langle z\rangle=1+|z|$, $\xi=2(z_+)^{3/2}/3$ and
$G=(2A(t_*){\mathfrak g})^{-1/2}h^{-1/6}$.
At a cut $|z|=R+O(d)$ on either side,
\begin{equation}\label{expand}
 \dv^{-1/2}=G|z|^{-1/4}(1+O(\ell)),\qquad
 \frac1h\left|\int_{t_*}^{t} P_0(v)\dd v\right|
 =\frac23|z|^{3/2}+O(\ell^{5/2}/h).
\end{equation}
Here $P_0=\kappa$ outside and $P_0=p=\arccos(D/(2A))$ inside.
Indeed $P_0={\mathfrak g}^{3/2}|t-t_*|^{1/2}(1+O(|t-t_*|))$.
The remainders after factoring the square root are smooth on their
respective closed sides. In particular their first derivatives are
bounded.

\subsection{Matching the ratio as well as the value}
Divide $y$ by $2\sqrt\pi F_0G$ and denote the result by $Y$.
At the positive cut $Y(z)=\Ai(z)(1+O(\omega))$ by \eqref{in},
\eqref{expand} and the positive-argument Airy asymptotics \cite{DLMF}.
To estimate the ratio use the differentiated asymptotic
\[
 (\log\Ai)'(z)=-\sqrt z-\frac1{4z}+O(z^{-5/2}).
\]
This follows by division of the first two terms of the expansions for
$\Ai'$ and $\Ai$. The logarithmic derivative in $z$ of the model
in \eqref{in} is
$-\sqrt z(1+O(\ell))-1/(4z)+O(h^{2/3})$ at the cut and its adjacent
step. Integrating over one step, the error is
$O(d\sqrt R\,\ell+d h^{2/3}+d R^{-5/2})=O(h^{3/4})$.
Together with \eqref{bound} this proves
\[
 \frac{Y(z+d)}{Y(z)}=\frac{\Ai(z+d)}{\Ai(z)}(1+O(h^{3/4})).
\]
Define the exact pair coefficients by
\begin{equation}\label{pair}
 \binom{Y(z)}{Y(z+d)}=\Phi(z)\binom{\mathfrak a_z}{\mathfrak b_z},
 \qquad
 \Phi(z)=\begin{pmatrix}\Ai(z)&\Bi(z)\\\Ai(z+d)&\Bi(z+d)\end{pmatrix}.
\end{equation}
The two Airy ratios differ in magnitude by at least $c d\sqrt R$,
by the corresponding positive logarithmic derivative for $\Bi$.
Solving the two equations, the fraction $\mathfrak b_z\Bi(z)/Y(z)$
is $O(h^{3/4}/(d\sqrt R))$. Hence at entry
\begin{equation}\label{entry}
 \mathfrak a_z=1+O(\omega),\qquad e^{2\xi(z)}|\mathfrak b_z|=O(h^{1/2}).
\end{equation}

\subsection{Weighted error propagation}
The classical Airy estimates used below are
\[
 |V(z)|\le C \langle z\rangle^{-1/4}e^{\varsigma\xi},\qquad
 |V'(z)|\le C \langle z\rangle^{1/4}e^{\varsigma\xi},
\]
where $(V,\varsigma)=(\Ai,-1)$ or $(\Bi,1)$.
They follow from \cite{DLMF} and compactness. Adjacent weights are
comparable since $d\sqrt{1+R}=O(\omega)$. The determinant in
\eqref{pair} is $d/\pi+O(d^3 \langle z\rangle)$ by the continuous Wronskian and
$V''=zV$, which cancels the second-order term. For the remainder
use $V'''=V+zV'$ and the preceding bounds.

Substitute $V$ into \eqref{rec} and divide the residual by the inward
edge coefficient. Its absolute value is at most
\begin{equation}\label{airyres}
 C d^4 \langle z\rangle^{7/4}e^{\varsigma\xi}.
\end{equation}
Indeed the sum of the two edges minus $2A$ is $O(h^2)$, their
difference is $O(h)$, and $D/A-2=d^2z+O(d^4z^2)$.
The antisymmetric term is bounded by $Chd\sup |V'|$.
The centered second difference contributes $d^2zV$ plus at most
$Cd^4\sup|2V'+z^2V|$, as follows by differentiating the Airy equation.
In particular replacing $D$ by $D_h$ contributes at most
$Ch^2 \langle z\rangle^{-1/4}e^{\varsigma\xi}$, absorbed since $h^2=O(d^6)$.
All suprema extend over one step. These bounds give \eqref{airyres}.

Let $c_z=(\mathfrak a_z,\mathfrak b_z)^T$. The exact transfer from $z$ to
$z-d$ applied to $\Phi(z)$ differs from $\Phi(z-d)$ only in its
first row, by the two signed residuals. Multiplication by
$\Phi(z-d)^{-1}$ gives $c_{z-d}=(1_{\!2}+E_z)c_z$ with entrywise bound
\[
 |E_z|\le C d^3\langle z\rangle^{3/2}
 \begin{pmatrix}1&e^{2\xi}\\e^{-2\xi}&1\end{pmatrix}.
\]
In the norm $|\mathfrak a_z|+e^{2\xi(z)}|\mathfrak b_z|$ the diagonal
transport due to the changing weight is nonexpanding inward.
The error sum is
\begin{equation}\label{sum}
 \sum_{|z|\le R+O(d)} C d^3\langle z\rangle^{3/2}
 \le C' d^2(1+R)^{5/2}=O(\omega).
\end{equation}
For clarity, write $B_z=e^{2\xi(z)}|\mathfrak b_z|$ and
$u_z=C d^3\langle z\rangle^{3/2}$. Since $\xi(z-d)\le\xi(z)$, the two inequalities are
\[
 |\mathfrak a_{z-d}-\mathfrak a_z|\le u_z(|\mathfrak a_z|+B_z),\qquad
 B_{z-d}\le B_z+u_z(|\mathfrak a_z|+B_z).
\]
The sum in \eqref{sum} uses at most $2R/d+4$ mesh points
independently of the fractional position of the turn.
The product of one plus the local bounds is at most the exponential
of their sum. Summing the increments of $\mathfrak a$ and the one-sided
bounds for the weighted absolute value of $\mathfrak b$ from \eqref{entry}
yields, uniformly throughout the window,
\begin{equation}\label{pairerr}
 |\mathfrak a_z-1|+e^{2\xi(z)}|\mathfrak b_z|\le C\omega .
\end{equation}
In particular the solution is positive for $z\ge0$ since
$\Bi(z)/\Ai(z)\le C e^{2\xi(z)}$ there.

\subsection{Allowed-side matching and the factor two}
Write $w=-z$ at the negative cut and
$\psi=2w^{3/2}/3+\pi/4$. The oscillatory expansions give
\[
 \sqrt\pi w^{1/4}\Ai(-w)=\sin\psi+O(w^{-3/2}),\qquad
 -\sqrt\pi w^{-1/4}\Ai'(-w)=\cos\psi+O(w^{-3/2}).
\]
Use the \emph{same} coefficients in \eqref{pair} for both entries.
Taylor's formula for their backward difference and \eqref{pairerr}
give
\begin{equation}\label{state}
 \sqrt\pi w^{1/4}
 \binom{Y(-w)}{[Y(-w)-Y(-w+d)]/(d\sqrt w)}
 =\binom{\sin\psi}{\cos\psi}+O(\omega).
\end{equation}
The difference error is $O(d\sqrt w)$ since $V''=zV$.
In particular there is no division of an uncontrolled scalar
$O(\omega)$ error by a small phase step.

Let $\phi(t)=h^{-1}\int_{t_*}^t p+\pi/4$ in the allowed interval.
At the cut, the two columns formed by the values and scaled
backward differences of $\dv^{-1/2}(\sin\phi,\cos\phi)$, divided by
$G w^{-1/4}$, are
$(\sin\psi,\cos\psi)^T$ and $(\cos\psi,-\sin\psi)^T$ up to $O(\omega)$.
Indeed the phase step is $d\sqrt w(1+O(\ell+h/\ell))$, the change
of relative amplitude is $O(h/\ell)$, and
$h/(\ell d\sqrt w)=O(\omega)$. By \eqref{expand} the phase mismatch
is $O(\omega)$. The matrix is uniformly invertible. Undoing the
scaling of $Y$ proves that the sine and cosine coefficients of $y$
in this pair basis are
\begin{equation}\label{two}
 2F_0\big(1+O(\omega),O(\omega)\big).
\end{equation}
This establishes the factor two with a two-component error estimate.

\section{Transport and normalization in the allowed interval}
Here $s$ denotes the distance to the nearer turn. Work from each
turn to a common fixed-width interior interval around $(x_-+x_+)/2$,
keeping the local sign convention of \eqref{rec}. In the allowed
region $p=\arccos(D/(2A))$, $\sin p\asymp\sqrt s$ near either
turn. The comparison solutions are $\dv^{-1/2}\exp(\pm i\phi)$.
The expansion used in \eqref{res} with $i p$ in place of $\kappa$
has cancelling first order since $\dv=2A\sin p$. Thus residuals
are $O(h^2s^{-2}\dv^{-1/2})$. The adjacent-value basis determinant
has magnitude comparable to $\dv^{-1}\sin p$ since the phase step
is $p+O(h/\sqrt s)$. Its inverse changes the bound for the
coefficient transfer error to $O(h^2s^{-5/2})$. More explicitly,
as in \eqref{pair}, a single nonzero residual row is multiplied by
an inverse with entries $O(\dv^{1/2}/\sin p)$.
The sum over $s\ge\ell-O(h)$ is $O(h\ell^{-3/2})=O(\omega)$.
Indeed the mesh sum is bounded by $Ch^2\ell^{-5/2}+
Ch\int_{\ell/2}^1 s^{-5/2}\dd s$. Iterating the transfer matrices
costs at most the exponential of this bound. Thus the exact real coefficients divided by $2F_0$ remain within
$O(\omega)$ of $(1,0)$, with single-step change $O(h^2s^{-5/2})$.

For $J$ the right and left local gauges differ by alternating signs.
In the common interior interval the two coefficient vectors, with
their factors $2F_0$ included, have comparable norms. In fact their
norms agree to relative $O(h)$. To see this use on adjacent values
$u,v$ the quadratic form
\[
 \mathcal N_p(u,v)^2
 =\dv\,\frac{u^2+v^2-2uv\cos p}{\sin^2p}.
\]
For a sine-cosine pair with frozen amplitudes and exact phase step
$\pm p$ this is exactly the squared coefficient norm. The smooth
interior variation perturbs it by relative $O(h)$ since $\sin p$
is bounded below. Reversing order changes nothing at frozen
coefficients. Replacing $v$ by $-v$ and $p$ by $\pi-p$ preserves it.
Consequently for the same eigenvector the absolute left and right
amplitudes $F_0$ agree up to relative $O(\omega)$, allowing an
overall sign on either half.

Normalize the rightmost component to one and use $F_0$ from
\eqref{in}. On each half the square in the truncated allowed interval is
\[
 4F_0^2\dv^{-1}(\sin^2\phi+O(\omega)).
\]
On the shifted grid the error per complete cell for a function $u$
is at most $h\int_{\rm cell}|u'|$. The two partial cells contribute
$O(h/\sqrt\ell)$ for $u=\dv^{-1}$, and the integral of $|u'|$
is $O(\ell^{-1/2})$ on the retained region.
The Riemann sum of $\dv^{-1}$ times $h$ differs from $\mathcal L_F$
over both halves by $O(\sqrt\ell+h/\sqrt\ell)$, including the
omitted integrals. For the oscillatory part write
$e^{2i\phi_j}=(e^{2i\phi_{j+1}}-e^{2i\phi_j})/
(e^{2i(\phi_{j+1}-\phi_j)}-1)$.
The quotient of $\dv^{-1}$ by this denominator is $O(s^{-1})$
and has derivative $O(s^{-2})$ in the continuous starting coordinate
of a step. This uses $p'=O(s^{-1/2})$ and a denominator of magnitude
at least $c\sqrt s$. Summation by parts bounds the oscillatory sum
times $h$ by $O(h/\ell)$.

In either Airy window the contribution to $h\sum y_j^2/F_0^2$ is
$O(hG^2d^{-1}\sqrt{1+R})=O(\omega)$ by \eqref{pairerr}.
On each remaining forbidden interval monotonicity bounds the absolute
value by that at the cut, $O(F_0\ell^{-1/4}e^{-c\ell^{3/2}/h})$.
We have proved
\[
 \sum y_j^2=\frac{2F_0^2}{h}\big(\mathcal L_F+O(\omega)\big).
\]
Since $\mathcal L_F$ is bounded away from zero, the unit eigenvector
$v^F$ therefore satisfies
\begin{equation}\label{terminal}
 \boxed{|v^F_{n-1}|^2=\frac{\pi}{c_*\mathcal L_F}
  e^{-2I_F/h}(1+O(h^{1/4})).}
\end{equation}

\section{Absolute indexing for the first Jacobi matrix}
Only $T$ is needed here. Conjugate it by alternating signs to give
positive off-diagonals. Both turns have $p=0$ and throughout the
allowed interval
\[
 p(x)=\arccos\left(\frac{M}{2x^2(1-x^2)}-1\right),
 \qquad 0<p\le\pi-c .
\]
We count variations ignoring zero entries. An interior zero has
opposite nonzero neighbors by the recurrence, and two consecutive
zeros are impossible.

\subsection{Counting across a turn}
For $w\ge0$ put $\mathcal R(w)=(\Ai(-w)^2+\Bi(-w)^2)^{1/2}$ and let
\[
 \Ai(-w)=\mathcal R(w)\sin\theta(w),\quad
 \Bi(-w)=\mathcal R(w)\cos\theta(w),\quad \theta(0)=\pi/6.
\]
Take the continuous real lift. By the Wronskian,
$\theta'=1/(\pi\mathcal R(w)^2)\asymp(1+w)^{1/2}$.
Furthermore
\begin{equation}\label{lift}
 \theta(w)=\tfrac23w^{3/2}+\pi/4+O(w^{-3/2})\quad(w\to\infty)
\end{equation}
as an equality of real phases. To fix the multiple of $2\pi$, the
oscillatory expansions first give this modulo $2\pi$, with a constant
integer for large $w$ by continuity. At the $j$th positive zero
$w_j$ of $\Ai(-w)$ one has $\theta(w_j)=j\pi$ by monotonicity, and
$2w_j^{3/2}/3=(j-1/4)\pi+O(j^{-1})$ by the indexed Airy zero expansion
\cite[Sec.~9.9(iv)]{DLMF}. This fixes the integer to zero.

At every mesh point $w=-z\ge0$ in the window the exact sign of
the locally positive solution is the sign of
$\sin(\theta(w)+\eta_w)$ with
$\eta_w=\arctan(\mathfrak b_{-w}/\mathfrak a_{-w})$. By \eqref{pairerr}
the angle is $O(\omega)$, and the coefficient transfer gives
\[
 |\eta_{w+d}-\eta_w|\le C d^3(1+w)^{3/2}.
\]
The increment of $\theta$ is comparable to $d\sqrt{1+w}$ and the
ratio of these bounds is $O(d^2(1+R))=o(1)$. Thus the exact total
angle increases by a number in $(0,\pi)$ at each step. At the first
nonnegative $w$ it belongs to $(0,\pi)$ and there were no earlier
variations. Up to a nonzero terminal entry the count is the floor
of the total angle divided by $\pi$, including crossings through
a zero entry under the stated convention.

To avoid an ambiguous floor at the matching point take a mesh point
in $[R-C/\sqrt R,R]$ with $|\sin\theta(w)|\ge 3/4$.
Such a point exists for a fixed large $C$ since the phase traverses
more than $2\pi$ and its mesh increment tends to zero. All estimates
at the negative cut hold at this point. Its distance to the turn is
$\ell(1+O(R^{-3/2}))$, \eqref{sum} only shortens, and the outer
estimates hold verbatim with lower cutoff $\ell/2$. The positive
cut remains fixed. By \eqref{lift} and \eqref{expand} the Airy phase
and the real WKB phase $\phi$ there differ by $O(\omega)$.

In the outer allowed interval the exact sign is that of
$\sin(\phi_j+\zeta_j)$ in each local normalization. By \eqref{two}
and the real coefficient transfer,
\[
 |\zeta_j|\le C\omega,\qquad
 |\zeta_{j+1}-\zeta_j|\le Ch^2s_j^{-5/2}.
\]
These statements follow by taking the principal arctangent of the
cosine coefficient divided by the positive sine coefficient.
The phase step before perturbation is the cell average of $p$,
at least $c\sqrt{s_j}$ and at most $\pi-c$. The perturbation divided
by $\sqrt{s_j}$ is $O(h^2/\ell^3)=o(1)$. Hence the full angle still
increases by a number in $(0,\pi)$ as we move inward. At the chosen
cut its floor agrees with the Airy floor by separation from multiples
of $\pi$. This proves for each half, up to any nonzero interior
node in the common interval, the exact count
$\lfloor(\phi_j+\zeta_j)/\pi\rfloor$.

\subsection{Joining the halves}
Let
\[
 \phi_L(x)=N\int_{x_-}^x p+\pi/4,\qquad
 \phi_R(x)=N\int_x^{x_+} p+\pi/4 .
\]
At an interior node and its right neighbor the two representations
of the eigenvector are proportional. After removing nonzero amplitude
factors, their two columns are, to additive $O(\omega)$,
\[
 \binom{\sin\phi_L}{\sin(\phi_L+p)},\qquad
 \binom{\sin\phi_R}{\sin(\phi_R-p)} .
\]
One may use the adjacent pair in the reverse order on the right,
since consecutive coefficients differ by $O(h^2)$ in the interior.
The determinant is $-\sin p\sin(\phi_L+\phi_R)+O(\omega)$.
Since $\sin p$ is bounded below here, for some integer $m$,
\begin{equation}\label{quant}
 \phi_L+\phi_R=N\int_{x_-}^{x_+} p+\pi/2=m\pi+O(\omega).
\end{equation}
Choose the joining node among two consecutive interior nodes with
$|\sin\phi_L|\ge c_0>0$. This is possible because the phase step is
bounded away from both $0$ and $\pi$. Then $|\sin\phi_R|\ge c_0/2$
and the actual entry is nonzero. At this node the two perturbed
phases sum to $m\pi+O(\omega)$ and each stays a fixed distance from
$\pi\mathbb Z$. Their two floors after division by $\pi$ therefore
sum to $m-1$. All edges have been counted once.

By discrete Sturm oscillation for positive off-diagonals the $k$th
smallest eigenvalue has $n-k$ variations. For completeness, the
successive leading monic minors $D_j(M)$ of the shifted characteristic
matrix $M1_{\!n}-h^4T$ obey
$D_{j+1}=(M-B_{h,j})D_j-A_{h,j}^2D_{j-1}$, $D_0=1$.
At the eigenvalue the entries of the positive-off-diagonal
eigenvector are proportional to $D_0,\ldots,D_{n-1}$ divided by
positive edge products. Variations of these minors equal the
number of eigenvalues of the leading $(n-1)$ block above $M$
by the signs of the elimination pivots $D_j/D_{j-1}$.
If a minor vanishes, use a small perturbation of $M$ since its
neighbors have opposite signs, and $D_{n-1}\ne0$ by the recursion.
Strict interlacing gives $n-k$. Thus $m=n-k+1$.
Finally $\int_{x_-}^{x_+} p=\pi(1-Q(M))$ by \eqref{Q}, and
\begin{equation}\label{number}
 \boxed{NQ(M)=N-n+k-\tfrac12+O_{\alpha,\eps}(h^{1/4})
 =k+\alpha/2-1+O_{\alpha,\eps}(h^{1/4}).}
\end{equation}

\section{The absolute constant}
Insert \eqref{terminal} for $T$ and $J$ and \eqref{lead} into \eqref{edge}.
The factors $\mathcal L_F$ agree, and the endpoint slopes give
$c_{*,J}/c_{*,T}=1/4$. Hence
\begin{equation}\label{pre}
 \lambda_k=2\pi\exp(-N\mathcal A(M))(1+O_{\alpha,\eps}(h^{1/4})),
 \qquad \mathcal A=\log16+2I_T-2I_J .
\end{equation}
For any $M_0\in(0,1)$ take $k/n\to Q(M_0)$. The trace law gives
$M\to M_0$. Dividing the logarithm of \eqref{pre} by $-N$ and using
Theorem~\ref{thma} for $H_{n,\alpha}$ as extended in Section~3, with $n/N\to1$, proves the identity
$\mathcal A(M_0)=S_{\rm id}(Q(M_0))=\mathcal S(M_0)$.
This comparison identifies the action pointwise on the entire open
interval without importing any error from the logarithmic law.
By \eqref{ellform} and \eqref{number},
$|M-M_k|=O_{\alpha,\eps}(h^{5/4})$ and
$N|\mathcal S(M)-\mathcal S(M_k)|=O_{\alpha,\eps}(h^{1/4})$.
Substitution in \eqref{pre} proves Theorem~\ref{thmb}.
\hfill$\square$

\paragraph{Scope of the argument.}
The order $h^{1/4}$ comes from the three bounds
$h\ell^{-3/2}$, $\ell^{5/2}/h$ and $\sqrt\ell$.
The proof does not establish a relative $O(1/n)$ estimate.
It does not treat merging turns, a turn approaching a singular
endpoint, or a relative estimate uniform over the full spectrum.
The logarithmic law and the interior relative law have different
ranges and error scales.

\subsection{Numerical diagnostic for the separate endpoint amplitudes}
Here $\alpha=1$ and $N=n$. The cancellation in \eqref{edge} could conceal a common normalization
error. We therefore test \eqref{terminal} for each matrix on its own.
The entries below are maxima over $k=n/4,n/2,3n/4$ of
\[
 \left|\exp\big(2\log|v^F_{n-1}|+2n I_F(M)
           +\log(c_*\mathcal L_F(M)/\pi)\big)-1\right| .
\]
\begin{center}
\begin{tabular}{rcc}
\toprule
$n$ & $T$ & $J$\\ \midrule
200   & $5.88467\cdot10^{-3}$ & $9.11489\cdot10^{-3}$\\
800   & $1.47338\cdot10^{-3}$ & $2.21435\cdot10^{-3}$\\
3200  & $3.6848\cdot10^{-4}$ & $5.4958\cdot10^{-4}$\\
12800 & $9.21287\cdot10^{-5}$ & $1.37145\cdot10^{-4}$\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, use the two scaled tridiagonals of Section 5
with positive off-diagonals. Obtain $M$ and a unit eigenvector $v$
by index selection with SciPy's \texttt{eigh\_tridiagonal} and driver
\texttt{stebz}. Put $j=\lfloor n(x_-+x_+)/2\rfloor$.
Starting with rightmost value one and missing neighbor zero,
recur backward to site $j$, dividing the pair by $10^{50}$
whenever the magnitude of the new component exceeds $10^{50}$.
If $l$ divisions occurred and $y$ denotes the scaled pair, use
\[
 \log |v_{n-1}|=
 \log\|(v_j,v_{j+1})\|_2-\log\|(y_j,y_{j+1})\|_2-50l\log 10.
\]
This avoids reading an exponentially small component directly.
Integrate $I_F$ with variable $1-x$ by adaptive quadrature with absolute and relative tolerances $10^{-12}$, and use
$\mathcal L_F=\pi Q'$ from \eqref{ellform}.
These double-precision diagnostics are not error certificates.
They do not justify a stronger rate or uniformity at either edge.

\subsection{Dependence on the fixed parameter}
The table gives $\lambda_{n/2}(H_{n,\alpha})\exp(N\mathcal S(M_{n/2}))$
from direct symmetric diagonalization in \texttt{mpmath} at $2n+32$
decimal digits. We integrated \eqref{ellform} after $M=u^2$ and
inverted $Q$ by a bracketed scalar root solve in double precision.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$\alpha$ & $n=32$ & $n=50$ & $n=80$\\\midrule
0.3&6.26481&6.27188&6.27630\\
0.5&6.20063&6.23128&6.25113\\
1&6.13671&6.19017&6.22536\\
1.5&6.20347&6.23243&6.25157\\
2&6.39909&6.35730&6.32947\\
5&11.24078&9.22783&8.03110\\
\bottomrule
\end{tabular}
\end{center}
The target is $2\pi=6.28318\ldots$. At $\alpha=5$, even $n=80$
leaves a relative discrepancy of about $28\%$. The constants in
the proof depend on $\alpha$, and the table gives no estimate
for a growing parameter.

\subsection{Connection with Slepian's problem}\label{sl}
For $0<W<1/2$ let $P_m(W)$ have entries
$\sin(2\pi W(i-j))/(\pi(i-j))$ for $i\ne j$ and diagonal $2W$.
Write $\mu_0(m,W)>\cdots>\mu_{m-1}(m,W)$ for its eigenvalues
in Slepian's zero-based convention \cite[Section 2]{Sl}.
Our Hilbert indices start at one.

\paragraph{Block form.}
For $m=2n$ split the coordinates into $2i$ and $2j+1$ and multiply
the respective coordinates by $(-1)^i$ and $(-1)^{j+1}$.
The same-parity off-diagonal entries vanish and the odd differences
give $\sin(\pi(2i-2j-1)/2)=(-1)^{i-j+1}$. Hence, by orthogonal
similarity,
\begin{equation}\label{block}
 P_{2n}(1/4)\simeq
 \begin{pmatrix}I_n/2&\mathcal D_n/\pi\\
 \mathcal D_n^{\,T}/\pi&I_n/2\end{pmatrix},\qquad
 (\mathcal D_n)_{ij}=\frac1{2i-2j-1}\quad(0\le i,j<n).
\end{equation}

\paragraph{Equality of the action functions.}
At $W=1/4$ the parameter $A_{\rm Sl}=\cos(2\pi W)$ in \cite{Sl} vanishes.
We write ${\mathfrak B}\in(0,1)$ for Slepian's scalar parameter in (43) and
(47) of that paper. We retain his local notation $L_1,\ldots,L_4$. Put
\[
 L_1({\mathfrak B})=\int_{\mathfrak B}^1\sqrt{\frac{x-{\mathfrak B}}{x(1-x^2)}}\dd x,\qquad
 L_3({\mathfrak B})=\int_0^{\mathfrak B} \sqrt{\frac{{\mathfrak B}-x}{x(1-x^2)}}\dd x.
\]
Then the following identities hold exactly.
\begin{equation}\label{actions}
 \boxed{Q({\mathfrak B}^2)=1-\frac{2}{\pi}L_1({\mathfrak B}),\qquad
 \mathcal S({\mathfrak B}^2)=2L_3({\mathfrak B}).}
\end{equation}
Indeed, $L_1'=-L_2/2$ and $L_3'=L_4/2$, where $L_2,L_4$ are
the integrals of $1/\sqrt{|x-{\mathfrak B}|x(1-x^2)}$ on $({\mathfrak B} ,1)$ and $(0,{\mathfrak B})$,
respectively. Differentiation is justified by the integrable inverse
square-root singularity and the vanishing endpoint term.
Put $c=(1-{\mathfrak B})/(1+{\mathfrak B})$. Substitution of $u=(1-x)/(1+x)$ produces
the measure $\dd u/\sqrt{(1+{\mathfrak B})u(1-u)|u-c|}$ with reversed
orientation. Taking $u=c\sin^2 v$ and $u=1-(1-c)\sin^2 v$,
respectively, gives
\[
 L_2=\frac{2\mathbf K(c)}{\sqrt{1+{\mathfrak B}}},\qquad
 L_4=\frac{2\mathbf K(1-c)}{\sqrt{1+{\mathfrak B}}}.
\]
Write $\zeta=\sqrt{t_-({\mathfrak B}^2)/t_+({\mathfrak B}^2)}$, so ${\mathfrak B} =2\zeta/(1+\zeta^2)$ and
$c=((1-\zeta)/(1+\zeta))^2$. Landen's transformation
\cite[Sec.~19.8(ii)]{DLMF}, in the parameter convention of Section~1,
gives
\[
 \mathbf K(c)=\frac{1+\zeta}{2}\mathbf K(1-\zeta^2),\qquad
 \mathbf K(1-c)=(1+\zeta)\mathbf K(\zeta^2).
\]
Since $t_+=1/(1+\zeta^2)$, \eqref{ellform} yields
$(\mathrm d/\mathrm d{\mathfrak B})Q({\mathfrak B}^2)=L_2/\pi$ and
$(\mathrm d/\mathrm d{\mathfrak B})\mathcal S({\mathfrak B}^2)=L_4$.
Now $L_1(0)=\pi/2$ and $L_3(0)=0$, proving \eqref{actions}.

\paragraph{Conjecture on individual eigenvalues.}
For fixed integer $\alpha\ge1$ the prolate size is $2N=2n+\alpha-1$.
We conjecture that uniformly for $k/n$ in compact subintervals of $(0,1)$,
\begin{equation}\label{spectral}
 \lambda_k(H_{n,\alpha})\sim
 2\pi\,\mu_{n+k+\alpha-2}(2n+\alpha-1,1/4).
\end{equation}
The complementary zero-based index in \cite[Eq.~(13)]{Sl} is
$2N-1-(n+k+\alpha-2)=n-k$. The action identities do not determine
the prefactor or the absolute index shift.

\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$ & $\alpha=1$ & $\alpha=2$ & $\alpha=3$\\
\midrule
32 & 0.989480 & 1.031325 & 1.161387\\
64 & 0.994793 & 1.015555 & 1.078985\\
128 & 0.997411 & 1.007750 & 1.039057\\
\bottomrule
\end{tabular}

\smallskip
\small Ratio of the left to the right side of \eqref{spectral} at $k=n/2$.
\end{center}
For $m=2N$ the parity split has $\lceil m/2\rceil$ rows and
$\lfloor m/2\rfloor$ columns in its upper right block. Its entries
are as in \eqref{block} divided by $\pi$. Singular value decomposition
gives pairs $1/2\pm s$ for each singular value $s$ of that block,
and one additional $1/2$ for odd $m$. We used $2n+60$ decimal digits,
taking $s$ at zero-based index $n-k$ in decreasing order and the
minus sign. The table gives no error guarantee.

\section{A conjecture on the Cauchy prefactor}
This section is independent of the proofs. For the unweighted
midpoint matrices of Theorem~\ref{thma}, let
$F_q=\operatorname{supp}((1-\rho_q)\dd t)$ and write $\omega_q$
for the probability measure minimizing the $K$-energy on $F_q$
without a density constraint. We use this notation only where
this measure exists and $\log\varphi'$ is integrable against it.

\paragraph{Conjecture (one free interval).}
Suppose $\varphi$ is real analytic with positive derivative on
$(0,1)$ and satisfies \eqref{cond}. Consider a compact mass interval
in $(0,1)$ throughout a neighborhood of which $F_q=[l(q),u(q)]$
lies strictly inside $(0,1)$, the endpoints are smooth, and
$0<\rho_q<1$ in its interior. Assume $1-\rho_q$ is a positive
smooth factor times $\sqrt{(t-l(q))(u(q)-t)}$ there, with the
factor extending smoothly and positively to the endpoints.
For $q=k/n$ in this compact interval we conjecture
\begin{equation}\label{conjecture}
 \lambda_k(C_n)=2\pi n
 \exp\left(-nS_\varphi\left(\frac{k-1/2}{n}\right)
 -\int_{F_q}\log\varphi'(t)\dd\omega_q(t)\right)(1+o(1)).
\end{equation}
The broader question is whether the same formula holds for all
grids of Theorem~\ref{thma} wherever the integral is defined.
In particular, disjoint free intervals could introduce extra
dependence on the numbers of points in the components.
For $\varphi(t)=t$ the integral vanishes and Theorem~\ref{thmb}
at $\alpha=1$ gives \eqref{conjecture} exactly at leading order.

\paragraph{Evaluation of the proposed factor.}
Write $x_-=\varphi(l(q))$, $x_+=\varphi(u(q))$.
In the physical coordinate $x=\varphi(t)$ the pushforward
of $\omega_q$ has density proportional to
\[
 \frac{1}{\sqrt{(x^2-x_-^2)(x_+^2-x^2)}}\quad(x_-<x<x_+).
\]
Indeed its potential derivative is zero by the principal value
calculation in Section~4. Continuity at the ends gives constant
potential throughout the conductor. Expanding the energy against
any competing finite-energy probability proves minimality. For this
use the positive exponential series of Section~2 term by term,
with finite mutual energy by Cauchy--Schwarz on partial sums.
For $\varphi(t)=e^{ct}$, $c>0$, reflection $t\mapsto1-t$
preserves the kernel and hence both equilibrium problems. Thus
$\int t\dd\omega_q=1/2$ and the proposed factor divided by $n$
is $2\pi e^{-c/2}/c$.

\paragraph{An exact identity motivating the correction.}
Use $t_i=(i+1/2)/n$. For interior arguments set
\[
 R(s,t)=\log\left|\frac{\varphi(s)-\varphi(t)}
 {(s-t)(\varphi(s)+\varphi(t))}\right|,\qquad
 R(t,t)=\log\frac{\varphi'(t)}{2\varphi(t)}.
\]
The Cauchy determinant formula gives exactly
\[
 \log\det C_I=
 2\sum_{\substack{i,j\in I\\i<j}}\log|t_i-t_j|
 +\sum_{i,j\in I} R(t_i,t_j)
 -\sum_{i\in I}\log\varphi'(t_i).
\]
Here the first sum runs over pairs in $I$. The diagonal correction
explains the candidate integrand. It does not establish the
asymptotics of the sum of minors or of an individual eigenvalue.

\subsection{A weighted formulation and its heuristic interpretation}
For $t_i=(i+1/2)/n$ define the weighted matrix
\[
 (\mathcal B_n)_{ij}=
 \frac{\sqrt{\varphi'(t_i)\varphi'(t_j)}}{n(\varphi(t_i)+\varphi(t_j))}.
\]
Under the same one-interval assumptions the corresponding conjecture is
\begin{equation}\label{weighted}
 \boxed{\lambda_k(\mathcal B_n)\sim
 2\pi\exp\left[-nS_\varphi\left(\frac{k-1/2}{n}\right)\right].}
\end{equation}
Here is the heuristic equivalence. For a positive weight $b(t)$,
put $\Lambda_s=\operatorname{diag}(b(t_i)^s)$ and
$C(s)=\Lambda_s C_n\Lambda_s$, $0\le s\le1$.
For a simple eigenvalue and a real unit eigenvector $v_k(s)$,
differentiating the eigenvalue equation gives
\[
 \frac{d}{ds}\log\lambda_k(C(s))=
 2\sum_i |v_k(s)_i|^2\log b(t_i).
\]
Indeed $C'(s)=\mathsf W C(s)+C(s)\mathsf W$ with $\mathsf W=\operatorname{diag}(\log b(t_i))$.
If these probability weights on the nodes converge to $\omega_q$
along the deformation, with enough control to integrate the displayed
averages in $s$, the predicted multiplier is
$\exp(2\int\log b\dd\omega_q)$. For unbounded $\log b$ this requires
tail control in addition to weak convergence. Taking
$b(t)=\sqrt{\varphi'(t)}$ cancels the integral in \eqref{conjecture}.
Dividing the matrix by $n$ gives \eqref{weighted}. Convergence for
the initial eigenvector alone would not justify this argument.
Neither asymptotic is used in the proofs.

\subsection{Numerical evidence}
Let $q_*= (k-1/2)/n$ and define
\[
 F_n=\frac{\lambda_k(C_n)}{n}e^{nS_\varphi(q_*)},\qquad
 G_n=\lambda_k(\mathcal B_n)e^{nS_\varphi(q_*)}.
\]
For $k=n/2$ the two tables use
$X_{\rm ext}=(8X_{80}-6X_{40}+X_{20})/3$ for $X=F,G$.
This extrapolation assumes corrections in inverse powers of $n$.
The first prediction is $2\pi\exp(-\int\log\varphi'\dd\omega_{1/2})$.
The second is $2\pi$ for every row. We diagonalized both matrices
separately, with $4n+40$ decimal digits.
\begin{center}\small
\begin{tabular}{lrrrrr}
\toprule
$\varphi(t)$ & $F_{20}$ & $F_{40}$ & $F_{80}$ & $F_{\rm ext}$ & Prediction\\\midrule
$t$ & 6.045799 & 6.166513 & 6.225358 & 6.283195 & 6.283185\\
$t^2$ & 7.115807 & 7.117728 & 7.113244 & 7.105130 & 7.105724\\
$t^3$ & 10.371601 & 10.579308 & 10.669274 & 10.749982 & 10.754790\\
$1+t$ & 6.129882 & 6.208399 & 6.246255 & 6.283175 & 6.283185\\
$0.2+t+t^3$ & 3.390994 & 3.438281 & 3.460890 & 3.482809 & 3.482855\\
$e^{3t}$ & 0.451805 & 0.459666 & 0.463512 & 0.467303 & 0.467323\\
$1/(1.2-t)$ & 2.261580 & 2.369829 & 2.424697 & 2.480060 & 2.480077\\
$0.3+\sin(1.4t)$ & 6.388094 & 6.507944 & 6.571577 & 6.637683 & 6.637529\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{lrrrrr}
\toprule
$\varphi(t)$ & $G_{20}$ & $G_{40}$ & $G_{80}$ & $G_{\rm ext}$ & Prediction\\\midrule
$t$ & 6.045799 & 6.166513 & 6.225358 & 6.283195 & 6.283185\\
$t^2$ & 6.215201 & 6.250302 & 6.267007 & 6.283151 & 6.283185\\
$t^3$ & 6.253081 & 6.268791 & 6.276157 & 6.283197 & 6.283185\\
$1+t$ & 6.129882 & 6.208399 & 6.246255 & 6.283175 & 6.283185\\
$0.2+t+t^3$ & 6.117404 & 6.202253 & 6.243211 & 6.283192 & 6.283185\\
$e^{3t}$ & 6.162352 & 6.225340 & 6.254903 & 6.283178 & 6.283185\\
$1/(1.2-t)$ & 6.100258 & 6.193331 & 6.238661 & 6.283187 & 6.283185\\
$0.3+\sin(1.4t)$ & 6.103766 & 6.195217 & 6.239638 & 6.283189 & 6.283185\\
\bottomrule
\end{tabular}
\end{center}
For the continuum
calculation we assumed one interval and solved for the missing
measure $(1-\rho_q)\dd t$ by imposing constant potential on the
free interval and mass $1-q$. In the logarithmic coordinate
$u=\log\varphi(t)$ we set $u=c+d\cos\theta$ on that interval
and expanded the missing density relative to $\dd\theta/\pi$ in
cosines. The nonlinear endpoint equations set that density to zero
at $\theta=0,\pi$. The singular part $-2\log|u-v|$ is integrated
by its cosine coefficients, the smooth remainder by midpoint
quadrature. We compared 128 and 256 modes and evaluated the
unconstrained factor separately by the displayed density above.
For $k/n=1/4,1/2,3/4$ the largest relative discrepancies of the
unweighted extrapolations among these eight families were approximately
$0.284\%,0.045\%,0.004\%$, respectively. Neither the one-interval
assumption for each example nor the extrapolation is certified.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in
developing and checking the mathematical arguments, drafting the
manuscript and preparing the numerical code.

\end{document}